\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={Common Graph Cores for Lorentzian Ward Operators on the Thrice-Punctured Sphere},pdfauthor={Atsuo Sadahiro},pdfsubject={Mathematical physics preprint; version 1.0},pdfkeywords={common graph core, Ward operators, subelliptic estimates, Mellin analysis}}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}{Lemma}[section]\newtheorem{corollary}{Corollary}\newtheorem{remark}{Remark}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}\newcommand{\Dmin}{\mathcal D_{\min}}\newcommand{\Dmax}{\mathcal D_{\max}}\newcommand{\norm}[1]{\left\lVert #1\right\rVert}\newcommand{\ip}[2]{\langle #1,#2\rangle}\newcommand{\ii}{\mathrm i}\newcommand{\ee}{\mathrm e}\newcommand{\dd}{\,\mathrm d}\newcommand{\supp}{\operatorname{supp}}\newcommand{\asympC}{\asymp}
\title{Common Graph Cores for Lorentzian Ward Operators on the Thrice-Punctured Sphere}
\author{Atsuo Sadahiro}
\date{Version 1.0 --- 4 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study an explicit noncommuting triple of symmetric second-order differential expressions on the flat space $L^2(\C\setminus\{0,1\})$, depending on four fixed real parameters. We give a proof of the equality of the compact-test common graph closure and the joint distributional maximal domain. The interior estimate gains $3/2$ derivatives, with a sharp exponent at the real characteristic set. At the three ends, a one-sided normal recurrence yields weighted regularity; a two-amplitude representation and a phase-sensitive gamma-ratio estimate then recover the critical exponential weight $-1/6$ and provide a bounded synthesis into the common graph. A separate example at zero external parameters shows that scalar radial truncations may have graph errors tending to infinity even for a vector in the compact-test closure. The optimal first-mode error diverges with an explicit asymptotic even among monotone cutoffs. Truncating its amplitude before applying the mode transfers instead produces compact smooth approximants. A measurable direct-integral extension follows. The results concern simultaneous graph membership with one application of each expression, not scalar essential self-adjointness or a physical inner-product identification.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{Introduction and main statements}\label{sec:intro}
Individual spectral decompositions and common graph domains answer different questions. Even for formally symmetric expressions with a Casimir relation, a compact-test core for the intersection of distributional domains is not an immediate consequence of spectral information for individual channels. The difficulty is especially pronounced at singular ends, where multiplying a maximal vector by a scalar cutoff can destroy cancellations between its angular modes.

The model below is specified entirely by differential expressions on a flat Hilbert space. It is motivated by the scalar principal series and recoupling of Lorentzian pair invariants. Ismagilov's Racah transforms \cite{Ismagilov} and Molchanov--Neretin's joint spectral analysis of commuting hypergeometric operators \cite{MN} address closely related representation-theoretic and spectral problems. Derkachov and Spiridonov give recoupling coefficients in integral and Mellin--Barnes forms \cite{DS}. The question here is instead the simultaneous graph closure of distinct, noncommuting pair channels. We do not assume a unitary identification of their domains with those in the cited spectral constructions. The compact-test estimate uses elementary Fourier uncertainty, with standard localized multiplier calculus for distributional regularity. The end argument employs Schur estimates and gamma asymptotics. For comparison, Pravda-Starov \cite{PS} studies global subelliptic estimates for systems of quadratic Weyl symbols; we reduce the local principal parts to an explicit degenerate Fourier model, not a direct application of that result. Its model-specific steps are the end isolation, one-sided phase-sensitive amplitude recovery, and the compact amplitude synthesis. Section~\ref{sec:comparison} compares the scalar channel directly with the real-parameter hypergeometric expressions; this is not an identification of their self-adjoint domains. A full priority comparison remains to be completed. The differential expressions in this paper also occur in the earlier semiclassical construction \cite{RouteB}: see its Eq.~(4.9), Proposition~2.4 and Theorem~8.5. That construction establishes approximation of prescribed smooth test vectors and identifies particular spectral extensions on an invariant domain. It does not establish compact-test density in the entire simultaneous distributional maximal graph. Here we work directly on the flat shape space; no moving semiclassical states or external angular projection are used. A related public preprint on harmonic cutoffs \cite{LITP1} instead compares auxiliary representatives under a rectangular harmonic projection; its Section 6 first-graph comparison assumes common-domain and coefficient properties. The present result is a common-core statement for explicit flat differential expressions, not a derivation of those auxiliary-space hypotheses. We do not claim the Ward expressions, the quotient construction, or those earlier approximation results as new.

Put $Z=\C\setminus\{0,1\}$, with Lebesgue area measure, and fix $\rho=(\rho_1,\ldots,\rho_4)\in\R^4$. Let $h_i=(1-\ii\rho_i)/2$. Define the holomorphic differential expressions, with $\partial=\partial_z$ and $d=z(1-z)$, by
\begin{align}
 \alpha&=1+h_1-h_2-h_3+h_4, & b&=2(1+h_1-h_2),\notag\\
 \gamma_0&=1+3h_1-h_2+h_3+h_4,&\kappa&=h_1-h_2+h_3+h_4,\notag\\
 L&=d\partial^2+(\alpha-bz)\partial+2h_1(h_2-1),\label{eq:L}\\
 M&=-(1-z)d\partial^2+(1-z)(\gamma_0 z-\alpha)\partial
          -2h_1(\kappa z-h_1+h_2-h_4),\label{eq:M}\\
 N&=c_\Sigma-L-M,\qquad
 c_\Sigma=\sum_{j=1}^3 h_j(h_j-1)-h_4(h_4-1).\label{eq:N}
\end{align}
For an expression $F$ in $z,\partial_z$ write $F^{\mathrm a}$ for the same expression in $\bar z,\partial_{\bar z}$ with the \emph{same} $h_i$, not their conjugates. Our three expressions are
\begin{equation}\label{eq:ops}
 D_{12}=L+L^{\mathrm a},\quad D_{13}=M+M^{\mathrm a},\quad D_{23}=N+N^{\mathrm a}.
\end{equation}
They are formally symmetric on $C_c^\infty(Z)$. The full two-branch identity is
\begin{equation}\label{eq:cas}
 D_{12}+D_{13}+D_{23}=c_\rho I,\qquad
 c_\rho=2c_\Sigma=\tfrac12(\rho_4^2-\rho_1^2-\rho_2^2-\rho_3^2-2).
\end{equation}
For the symmetry, if the one-branch coefficients are $(d_j,b_j,c_j)$, the adjoint conditions are $b_j+\overline{b_j}^{\,\mathrm{coef}}=2d_j'$ and $c_j-\overline{c_j}^{\,\mathrm{coef}}=d_j''-(\overline{b_j}^{\,\mathrm{coef}})'$, where conjugation acts on coefficients only; direct substitution of $\bar h_i=1-h_i$ gives both. The identity \eqref{eq:cas} follows from \eqref{eq:N}. The principal commutator is nonzero (see Section~\ref{sec:local}).

Let $\mathcal J=\{12,13,23\}$ and use the norm
\begin{equation}\label{eq:graph}
 \norm{u}_G^2=\norm{u}_2^2+\sum_{j\in\mathcal J}\norm{D_j u}_2^2.
\end{equation}
Define $\Dmax=\{u\in L^2(Z):D_j u\in L^2(Z)\text{ distributionally for all }j\}$ and $\Dmin$ to be the closure of $C_c^\infty(Z)$ in this norm. The maximal graph is closed by distributional convergence. By \eqref{eq:cas}, any two distinct pair channels give an equivalent graph norm at fixed $\rho$.

\begin{theorem}[Simultaneous graph core]\label{thm:core}
For every fixed $\rho\in\R^4$ the domains of the differential expressions \eqref{eq:ops} satisfy $\Dmin=\Dmax$.
\end{theorem}
\begin{theorem}[Sharp interior regularity]\label{thm:local}
For every open $U\Subset Z$ there is $C_{U,\rho}$ such that
\begin{equation}\label{eq:local}
 \norm{v}_{H^{3/2}(\R^2)}\le C_{U,\rho}\bigl(\norm{D_{12}v}_2+\norm{D_{23}v}_2+\norm{v}_2\bigr),\quad v\in C_c^\infty(U).
\end{equation}
Every joint distributional maximal vector is locally $H^{3/2}$. On compacts disjoint from the real axis the estimate improves to $H^2$. On any neighborhood of a real point of $Z$ the exponent $3/2$ in \eqref{eq:local} cannot be increased.
\end{theorem}
\begin{theorem}[Scalar cutoff obstruction]\label{thm:cut}
At $\rho=0$ there exists a locally smooth $V\in\Dmin$, supported in a neighborhood of zero, with the following properties. Write $t=-\log|z|$. For every sufficiently large $L$ and every smooth scalar function $\chi(t)$ equal to one for $t\le L$ and zero for all sufficiently large $t$, the normal output $A$ defined in \eqref{eq:normal} satisfies
\begin{equation}\label{eq:cutbound}
 \norm{A(\chi V-V)}_{L^2(\dd t\dd\theta)}\ge
 \frac{5\ee^{L/6}}{121\sqrt{3(L+1)^2+18(L+1)+54}}.
\end{equation}
The graph controls this normal-output norm by a fixed constant. Thus scalar radial cutoff errors diverge as $L\to\infty$, with no restriction on transition width, monotonicity or derivatives. Nevertheless, there are $V_n\in C_c^\infty(Z)$ obtained by truncating an amplitude before mode synthesis, with $\norm{V_n-V}_G=O(n^{-1/2})$.
\end{theorem}

Theorems~\ref{thm:local} and \ref{thm:core} are proved in Sections~\ref{sec:local}--\ref{sec:closure}; the counterexample is in Section~\ref{sec:obstruction}. Throughout, constants are allowed to depend on the fixed real parameters, the chart, and fixed cutoffs. In particular there is no claim of parameter-uniform graph estimates on all of $\R^4$.

\section{Interior estimates and the initial end weight}\label{sec:local}
At the ends use coordinates $w=z$, $w=z-1$, and at infinity the unitary chart $Uf(w)=|w|^{-2}f(1/w)$. Use the following active and inactive expressions:
\begin{center}
\begin{tabular}{@{}ccccc@{}}\toprule
End & Active $D_a$ & Inactive $D_i$ & $a$ & $(\beta_1,\beta_2)$\\\midrule
$0$ &$D_{12}$&$D_{23}$&$+1$&$(0,\rho_1-\rho_2-\rho_3+\rho_4)$\\
$1$ &$D_{12}$&$D_{13}$&$-1$&$(0,\rho_1-\rho_2+\rho_3-\rho_4)$\\
$\infty$ &$UD_{23}U^{-1}$&$UD_{12}U^{-1}$&$+1$&$(-2\rho_1,-\rho_1+\rho_2-\rho_3-\rho_4)$\\\bottomrule
\end{tabular}
\end{center}
Here $D_a,D_i$ denote the full two-branch expressions in the corresponding coordinates, and $a$ is a sign, not an amplitude. In each chart the one-branch principal coefficients are $aw-w^2$ and $-w^2+aw^3$; the active first coefficient is $O(1)$, inactive first coefficient $O(w)$, active scalar term at worst $O(w^{-1})$, and inactive scalar term regular. These facts follow from \eqref{eq:L}--\eqref{eq:N} and, at infinity, the explicit change $(d,b,c)\mapsto(w^4d(1/w),4w^3d(1/w)-w^2b(1/w),2w^2d(1/w)-wb(1/w)+c(1/w))$. In particular the possible pole is not discarded.

\subsection{An elementary uniform Fourier estimate}
On a fixed annulus $1/2<|z|<4$, use $w=Rz$, $0<R\le1/8$, and set $P_R=R D_a$, $Q_R=D_i$ after pullback. Their rescaled coefficients and derivatives are uniformly bounded on compact subannuli, including the limit $R=0$, by the polynomial and pole orders above. For the scaled pair the one-branch principal coefficients are $d=az-Rz^2$ and $-azd$. For the original interior pair $(D_{12},D_{23})$ use $d=z(1-z)$ and $a=1$. Set $b_0=\operatorname{Re}d$, $e_0=\operatorname{Im}d$, $X=\partial_x^2-\partial_y^2$ and $Y=y\partial_x\partial_y$. Taking both Wirtinger branches, the exact second-order parts satisfy
\begin{equation}\label{eq:model-reduction}
 \begin{pmatrix}P_{\rm pr}\\ Q_{\rm pr}+axP_{\rm pr}\end{pmatrix}
 =\begin{pmatrix} b_0/2 & e_0/y\\ a y e_0/2 & -a b_0\end{pmatrix}
 \begin{pmatrix}X\\Y\end{pmatrix},\qquad \det M=-a|d|^2/2.
\end{equation}
Here $e_0/y$ denotes its polynomial extension ($a-2Rx$ or $1-2x$), and $ax$ acts by left multiplication. The inverse matrix is smooth and bounded on each interior compact. In the scaled annulus $|d|\ge1/4$, so the inverse and its coefficients are uniformly bounded. Including the lower-order terms gives $\norm{Xv}_2+\norm{Yv}_2\le C(\norm{Pv}_2+\norm{Qv}_2+\norm{v}_{H^1})$ on the respective compact tests, uniformly in $R$ for the annular pair.

\begin{lemma}[Whole-plane model estimate]\label{lem:fouriermodel}
With the unitary Fourier convention, every $v\in C_c^\infty(\R^2)$ satisfies
\begin{equation}\label{eq:fouriermodel}
 \norm{v}_{H^{3/2}}^2\le2\bigl(\norm{Xv}_2^2+\norm{Yv}_2^2+\norm{v}_{H^1}^2\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Fix horizontal frequency $\xi$, put $\lambda=|\xi|$, $F(\eta)=\widehat v(\xi,\eta)$, $G=(\eta F)'$, $s=\lambda^2+\eta^2$, and $d_0=\eta^2-\lambda^2$. The respective output energies at this frequency are $A=\norm{d_0F}_2^2$ and $B=\lambda^2\norm G_2^2$; the Fourier transform of $Yv$ is $-\ii\xi G$. By integration by parts (the Fourier transform is Schwartz),
\[
 2\operatorname{Re}\int d_0 F\overline G\dd\eta
 =\int [2d_0-(\eta d_0)']|F|^2\dd\eta=-\int s|F|^2\dd\eta.
\]
Consequently
\[
 A+B-\lambda\int s|F|^2\dd\eta=\norm{d_0F+\lambda G}_2^2\ge0.
\]
Since $(1+s)^{3/2}\le1+\tfrac32s+s^{3/2}$ and, for $s>0$,
\[
 s^{3/2}-\sqrt2\lambda s=\frac{s d_0}{\sqrt{s}+\sqrt2\lambda}
 \le |d_0|\sqrt{s}\le\epsilon d_0^2+s/(4\epsilon),
\]
with the inequality also true at $s=0$, integration in both frequencies gives
\[
 \norm v_{H^{3/2}}^2\le(\sqrt2+\epsilon)\norm{Xv}_2^2
 +\sqrt2\norm{Yv}_2^2+(3/2+1/(4\epsilon))\norm v_{H^1}^2.
\]
Take $\epsilon=1/2$. This establishes \eqref{eq:fouriermodel} directly, without separating characteristic windows. The constant is an upper bound, not an assertion of optimality.
\end{proof}
Combining \eqref{eq:model-reduction} and \eqref{eq:fouriermodel}, absorb $H^1$ using $t\le\delta t^{3/2}+4/(27\delta^2)$ for $t\ge1$ and small $\delta$. This proves \eqref{eq:local} and the uniform annular compact-test estimate, without sharp G\aa rding. The constant 2 applies only to the whole-plane model, not to the full Ward estimates. Away from the real axis $Y$ controls $\partial_x\partial_y$, and $(\xi^2-\eta^2)^2+4\xi^2\eta^2=(\xi^2+\eta^2)^2$ gives the $H^2$ bound after absorbing $H^1$.

For sharpness choose compact smooth nonzero $\phi(x),\psi(y)$ near a real interior point and let $v_n=n^{1/4}\phi(x)\psi(\sqrt n\,y)\exp(\ii n(x+y))$. Its $L^2$ norm is constant and $\norm{v_n}_{H^s}\gtrsim n^s$ for $s\ge0$ by Fourier translation and scaling. The $n^2$ terms cancel in $X$; in $Y$ they carry $y=O(n^{-1/2})$ on the support. Derivatives on the envelopes and lower-order terms give at most $O(n^{3/2})$ in the Ward outputs by the bounded coefficient matrix, excluding higher exponents.

For completeness the principal symbols (up to a common sign) are $p=\operatorname{Re}[d(k-\ii l)^2]/2$, $q=\operatorname{Re}[-azd(k-\ii l)^2]/2$. On the real joint characteristic set $y=0$, $l=\pm k$, their Poisson bracket is $a d(x)^2 k^3$, with the convention $\{p,q\}=p_kq_x+p_lq_y-p_xq_k-p_yq_l$. It is nonzero for nonzero characteristic covectors, so the original pair does not commute on tests. This bracket calculation is not needed for the Fourier estimate.

\subsection{Distributional regularity and compact-interior density}
We justify the estimate on maximal vectors without assuming the desired core. Suppose $u,Pu,Qu\in L^2_{\rm loc}$. For $s\in\{0,1/2,1\}$, $\alpha_s=1-s$, let $m_\delta(\xi)=\langle\xi\rangle^{-\alpha_s}j(\delta\xi)$ with $j\in C_c^\infty$ equal to one near zero and $0<\delta\le1$. Include $m_0(\xi)=\langle\xi\rangle^{-\alpha_s}$ as the limiting multiplier. Uniformly in $\delta$, $|\partial^\nu m_\delta(\xi)|\le C_\nu\langle\xi\rangle^{-\alpha_s-|\nu|}$: derivatives on $j$ are confined to a fixed scaled annulus. For $a_0\in C_c^\infty$ and any real $b$, we have
\begin{equation}\label{eq:localcomm27}
 \norm{[a_0,m_\delta(D)]f}_{H^{b+\alpha_s+1}}\le C\norm f_{H^b}.
\end{equation}
Indeed the Fourier kernel is proportional to $\widehat a_0(\xi-\eta)(m_\delta(\eta)-m_\delta(\xi))$. The mean-value formula and Peetre's inequality bound the symbol difference by $C|\xi-\eta|\langle\xi-\eta\rangle^{\alpha_s+1}\langle\eta\rangle^{-\alpha_s-1}$. Transferring the output Sobolev weight to $\eta$ adds a factor $\langle\xi-\eta\rangle^{|b+\alpha_s+1|}$. Young's inequality against the rapidly decreasing $\widehat a_0$ proves \eqref{eq:localcomm27}, including negative $b$. Between separated compact supports the multipliers are uniformly smoothing: for a fixed number of kernel derivatives, sufficiently many integrations by parts in the direction $x-y$ give an integrable frequency majorant. These are the localized multiplier estimates used below (cf.~\cite{Hormander}).

Choose compact cutoffs $\chi,\chi'$ with $\chi'=1$ near $\supp\chi$, and extend the operator coefficients smoothly with compact support, unchanged near these cutoffs. Put $v=\chi' u$ and suppose $v\in H^s$. The compact smooth tests $\chi m_\delta(D)v$ have $P$-output
\begin{align*}
 &\chi m_\delta(D)(\chi' Pu)+\chi m_\delta(D)[P,\chi']u\\
 &\qquad+\chi[P,m_\delta(D)]v+[P,\chi]m_\delta(D)v.
\end{align*}
The terms are controlled in $L^2$ by the given output, separated supports (moving a distributional derivative onto the kernel), \eqref{eq:localcomm27} with $b=s-2$ for the highest derivatives, and the $H^s\to H^1$ multiplier bound, respectively. The same holds for $Q$. Write $F_J=\norm u_{L^2(J)}+\norm{Pu}_{L^2(J)}+\norm{Qu}_{L^2(J)}$ on a larger relatively compact chart region $J$ containing the supports. By the compact-test estimate and weak compactness, $\chi\Lambda^{-\alpha_s}v\in H^{3/2}$ with norm at most $C(F_J+\norm v_{H^s})$. To invert the multiplier locally use the identity
\[
 \Lambda^{-\alpha_s}(\chi u)=\chi\Lambda^{-\alpha_s}v+[\Lambda^{-\alpha_s},\chi]v.
\]
The last term belongs to $H^2$ by \eqref{eq:localcomm27}. It follows that $\norm{\chi u}_{H^{s+1/2}}\le C(F_J+\norm{\chi'u}_{H^s})$. Four fixed nested cutoffs suffice, applying this estimate first with $s=0$, then $s=1/2$, then $s=1$. This proves local $H^{3/2}$ regularity. On a compact away from the real axis, the same argument with $s=1$, $\alpha_s=0$ and the $H^2$ compact-test estimate gives local $H^2$. No graph density has been used.

If such a vector has compact interior support, ordinary compact mollification converges in its graph. For a smooth coefficient $a_0$, integrate by parts once in the kernel of $[a_0\partial_i\partial_j,K_\delta]$ to make it act on $\partial_j u$. Both Schur integrals are uniformly bounded by a constant times $\norm{K_\delta}_1+\norm{|x|\nabla K_\delta}_1$, since $a_0(x)-a_0(y)=O(|x-y|)$ on the larger compact. First and zeroth orders are simpler. The commutators converge strongly to zero on smooth functions, hence on $H^1$ by density. The supports of the mollified vectors stay in a compact subset of $Z$. This proves compact-interior graph approximation and completes Theorem~\ref{thm:local}.

\subsection{Uniform annular localization}\label{sec:annulus}
For a distributional maximal vector on an annulus let $u_R(z)=u(Rz)$ in the selected chart. Choose four fixed nested cutoffs in $J=\{1/2<|z|<4\}$, the innermost $\chi_0$ equal to one on $1\le|z|\le2$. The three finite bootstrap applications above have constants uniform in $R$: the scaled compact-test estimate, coefficient derivative bounds, supports and their separations are uniform. Thus
\[
 \norm{\chi_0u_R}_{H^{3/2}}\le C\bigl(\norm{u_R}_{L^2(J)}+\norm{P_Ru_R}_{L^2(J)}+\norm{Q_Ru_R}_{L^2(J)}\bigr).
\]
For $R_j=2^{-j}$ with $j$ sufficiently large, square the estimate and multiply by $R_j^2$. By the change of area variable, the three weighted squared norms on the right become, on the physical annulus $R_jJ$, respectively,
\[
 \norm{u}_{L^2(R_jJ)}^2,\qquad R_j^2\norm{D_a u}_{L^2(R_jJ)}^2,\qquad \norm{D_i u}_{L^2(R_jJ)}^2.
\]
Since $R_j\le1$ and the enlarged annuli have bounded overlap, summation gives
\begin{equation}\label{eq:seed}
 \sum_j R_j^2\norm{\chi_0 u(R_j\cdot)}_{H^{3/2}}^2\le C\norm{u}_G^2
\end{equation}
for a vector localized near the end (finitely many outer annuli may be included by local regularity). In cylinder coordinates $r=|w|=\ee^{-t}$, $w=r\ee^{\ii\theta}$, this implies $ru\in H^1(\R\times S^1)$ for end-localized $u$. The graph localization itself uses only compact transition supports and the interior $H^1$ estimate.

\section{Exact end graph and one-sided weighted estimate}\label{sec:ends}
Write $E=-\partial_t$, $T=\partial_\theta$, $\mathsf P(X)=(X-\ii\beta_1)(X-\ii\beta_2)$ with the roots in the table. The two-branch normal operator is
\begin{equation}\label{eq:normal}
 A=\tfrac a4\bigl[\ee^{-\ii\theta}\mathsf P(E-\ii T)+\ee^{\ii\theta}\mathsf P(E+\ii T)\bigr].
\end{equation}
The exact isolation is
\begin{align}
 rD_a&=A+rB+rC_1,\label{eq:iso1}\\
 rD_i&=-r^2 A+(1-2ar\cos\theta)rB+r^2 C_2,\label{eq:iso2}
\end{align}
where $B$ is a constant-coefficient cylinder operator with second part $-(E^2-T^2)/2$, and $C_1,C_2$ have order at most one with bounded coefficients. For verification, the substitutions for a one-branch term $d(w)\partial_w^2+b(w)\partial_w+c(w)$ are
\[
 r\left[\frac{d(w)}{4w^2}(J^2-2J)+\frac{b(w)}{2w}J+c(w)\right],\quad J=E-\ii T,
\]
with $w=r\ee^{\ii\theta}$ and the opposite signs of $\theta,T$ for the other branch. Collect powers of $r$: for the active operator they are $A+rB_a$; for the inactive they are $rB+r^2 B_i$. The order-two terms of $B_a-B$ and $B_i+A+2a\cos\theta B$ vanish. The $r^0$ term of the active operator is exactly \eqref{eq:normal}; the coefficient of $r$ in the inactive operator is angularly constant. For completeness the first/zeroth coefficients of $B=-(E^2-T^2)/2+b_E E+b_0$ are
\begin{center}\small
\begin{tabular}{@{}clp{8.1cm}@{}}\toprule
End & $b_E$ & $b_0$\\\midrule
$0$ & $-1+\ii(\rho_1+\rho_4)$ & $-1+\ii(\rho_1+\rho_4)+(\rho_1^2-\rho_2^2-\rho_3^2+\rho_4^2)/2+\rho_1\rho_4$\\
$1$ & $-1+\ii(\rho_1+\rho_3)$ & $-1+\ii(\rho_1+\rho_3)+\rho_1\rho_3$\\
$\infty$ & $-1+\ii(-\rho_1+\rho_2)$ & $-1+\ii(-\rho_1+\rho_2)-\rho_1\rho_2$\\\bottomrule
\end{tabular}
\end{center}
These computations retain all lower-order terms via the displayed substitution, including the infinity pole. All subsequent identities are distributional.

For a vector supported in a fixed sufficiently late half-cylinder, the coefficient matrix of $A,rB$ in \eqref{eq:iso1}--\eqref{eq:iso2} has determinant $\Delta=1-2ar\cos\theta+r^2\ge(1-r)^2$. Explicitly, with $F_1=rD_a u-rC_1u$ and $F_2=rD_i u-r^2C_2u$,
\[
 Au=\frac{(1-2ar\cos\theta)F_1-F_2}{\Delta},\qquad
 rBu=\frac{r^2F_1+F_2}{\Delta}.
\]
For $r\le1/4$ both rows have uniformly bounded coefficients; the lower-order outputs are controlled by $ru\in H^1$ since $rEu=E(ru)-ru$, $rTu=T(ru)$. Since multiplication by $r$ converts the physical area $r\dd r\dd\theta$ to cylinder $L^2$ for outputs, and \eqref{eq:seed} controls $ru\in H^1$, we obtain the equivalent graph norm and converse membership criterion
\begin{equation}\label{eq:endgraph}
 \norm u_G\asympC \norm{Au}_2+\norm{rBu}_2+\norm{ru}_{H^1}.
\end{equation}
All norms on the right are cylinder norms. Conversely if the right is finite, \eqref{eq:iso1}--\eqref{eq:iso2} and \eqref{eq:cas} give maximal membership. Use Fourier coefficients with orthonormal angular modes $\ee^{\ii m\theta}/\sqrt{2\pi}$. Equation \eqref{eq:normal} gives
\begin{equation}\label{eq:rec}
 (Au)_n=\tfrac a4\bigl[\mathsf P(E+n+1)u_{n+1}+\mathsf P(E+1-n)u_{n-1}\bigr].
\end{equation}

\begin{lemma}[One-sided estimate]\label{lem:onesided}
Set $A_s=\ee^{st}A\ee^{-st}$. Uniformly for $s\in[-1,-1/3]$, a distributional vector $v\in L^2(\dd t\dd\theta)$ supported in $t\ge T_0$ with $A_s v\in L^2$ satisfies $\norm v_{H^1}\le C\norm{A_sv}_2$.
\end{lemma}
\begin{proof}
Use the Fourier convention inverse $\ee^{\ii t\xi}$, write $z_s=s-\ii\xi$, $D_j=\mathsf P(z_s+j)$, $R_f=1+|\xi|$, $q=2+2s$, $\gamma=-2s$ (so $q+\gamma=2$). The notation $D_j$ in this proof denotes a scalar multiplier, not a Ward channel. On either signed high branch $m=k+2l$, $k=2$ or $3$, set $h_k=1$, $h_{m+2}=-D_{-m}h_m/D_{m+2}$. All factors are nonzero. Telescoping gives
\begin{equation}\label{eq:products}
 h_m=(-1)^l\frac{D_k}{D_m}\prod_{j=k,k+2,\dots,m-2}\frac{D_{-j}}{D_j},\quad
 |h_m|\asympC\frac{R_f^q}{(m+R_f)^q},\quad |D_mh_m|\asympC R_f^q(m+R_f)^\gamma.
\end{equation}
For the bounds, let $\eta=\xi+\beta_i$ and $g_j(x)=\frac12\log((j+x)^2+\eta^2)$. For $j\ge2$ and $|x|\le1$, $|g_j''(x)|\le4/j^2$, hence $g_j(-s)-g_j(s)=-2sj/(j^2+\eta^2)+O(j^{-2})$. The parity sum of $j/(j^2+\eta^2)$ equals $\frac14\log[(m^2+\eta^2)/(k^2+\eta^2)]+O(1)$, by comparing with half the integral and using the derivative bound $j^{-2}$. The product has two factors indexed by $i$; $|D_m|\asymp m^2+R_f^2$ and $1+|\eta|\asymp R_f$. This gives \eqref{eq:products}. The constants are uniform on the stated closed weight interval.

The rising-product identity also reads $h_m=(-1)^l\prod_i((k-z_s+\ii\beta_i)/2)_l/((k+2+z_s-\ii\beta_i)/2)_l$, with $(x)_l$ the rising factorial. Fixed-frequency gamma asymptotics \cite{DLMF} give the nonzero limit
\[
 (-1)^l m^q\ee^{-\ii(2\xi+\beta_1+\beta_2)\log m}h_m\longrightarrow c_k(z_s),
\]
where $c_k(z_s)$ is the gamma product in \eqref{eq:ck} with anchor $k=2$ or 3; the normalized factors are bounded by $CR_f^q$ by \eqref{eq:products}. With $f=A_s v$, $y_m=\widehat v_{\pm m}/h_m$, the recurrence gives $y_{m+2}-y_m=4\widehat f_{\pm(m+1)}/(aD_{m+2}h_{m+2})$. The increments are absolutely summable for almost every $\xi$ since $\gamma\ge2/3>1/2$. Cauchy--Schwarz and \eqref{eq:products} give
\[
 \sup_m |y_m|\le |\widehat v_{\pm k}|+C R_f^{-3/2}\norm{\widehat f(\xi)}_{\ell^2}.
\]
Let $y_\infty$ be the limit, for almost every frequency. Here all recurrences follow from the distributional equation and hence hold simultaneously outside a single null set, since the mode set is countable. If $q\le1/2$, square summability of $\widehat v$ forces $y_\infty=0$. If $q>1/2$, the normalized sequence $(-1)^l m^q\ee^{-\ii(2\xi+\beta_1+\beta_2)\log m}\widehat v_{\pm m}$ tends strongly in Fourier-weighted $H^{-q}$ to $c_k y_\infty$ by dominated convergence. Its inverse transform is a scalar multiple of $v_{\pm m}(t-2\log m)$, supported in $t\ge T_0+2\log m$. In detail, the normalized transforms are dominated in $H^{-q}$ by $C(|\widehat v_{\pm k}|+R_f^{-3/2}\|\widehat f(\xi)\|_{\ell^2})$ after multiplication by $\langle\xi\rangle^{-q}$; this is square integrable. Thus the convergence is distributional on the full cylinder frequency line. The distributional limit must vanish; since $c_k\ne0$, again $y_\infty=0$. This support argument uses the full frequency line, not a frequency truncation.

Sum the increments backwards. Equation \eqref{eq:products} gives, for $m\ge2$,
\[
 (1+\xi^2+m^2)^{1/2}|\widehat v_{\pm m}|\le C(m+R_f)^{\gamma-1}\sum_{j\ge m}(j+R_f)^{-\gamma}|\widehat f_{\pm(j+1)}|.
\]
Enlarging the parity sum is harmless for this upper bound. The kernel $(m+R_f)^{\gamma-1}(j+R_f)^{-\gamma}\mathbf1_{j\ge m}$ has Schur row and column bounds with weights $(j+R_f)^{-1/2}$ of $1+1/(\gamma-1/2)$ and $\max(1,1/(\gamma-1/2))$. These follow by integral comparison of the power sums; for a nonnegative column exponent bound by the last summand times the number of terms. Hence the high modes are controlled in $H^1$. The low equations (the same shifts occur on the reflected branch) $D_{-1}\widehat v_{\pm1}=4\widehat f_{\pm2}/a-D_3\widehat v_{\pm3}$ and $D_0\widehat v_0=4\widehat f_1/a-D_2\widehat v_2$ recover the remaining modes because the denominators have modulus comparable to $R_f^2$, and the numerators' coefficients are $O(R_f^2)$. Integration in $\xi$ proves the claim.
\end{proof}

\begin{lemma}[Continuation to the subcritical line]\label{lem:continue}
An end-localized maximal vector satisfies $\ee^{-t/3}u\in H^1$.
\end{lemma}
\begin{proof}
The initial line $s=-1$ is supplied by \eqref{eq:seed}. Suppose $\ee^{st}u\in H^1$, and take $s'=s+\delta\le-1/3$, $\delta>0$ small. Choose smooth nonnegative $\zeta$ vanishing for negative argument, with $0\le\zeta'\le1$, affine of slope one after argument 1, and bounded second derivative. Put $w_L=\ee^{s't-\delta\zeta(t-L)}u$. At fixed $L$ this is $H^1$ and has one-sided support, by the known weight. The product rule in \eqref{eq:normal} gives $\norm{A_{s'} w_L}_2\le \norm{Au}_2+C\delta\norm{w_L}_{H^1}$: the forcing factor is bounded by one on the late support, and logarithmic derivatives of the damping are $O(\delta)$. Apply Lemma~\ref{lem:onesided} and absorb the last term for a uniform small $\delta$. Weak compactness as $L\to\infty$ gives the improved weight. Finitely many steps reach $-1/3$. No density at an end was used.
\end{proof}
The unrestricted Hardy kernel above fails at $\gamma=1/2$ (take $R_f=1$, $f_j=(j+1)^{-1/2}$ for $2\le j\le n$; its output at $m=2$ yields squared norm ratio at least $\frac13\sum_{j=2}^n(j+1)^{-1}$). Thus this argument alone does not reach the weight $s=-1/4$, much less $-1/6$.

\section{Two amplitudes and uniform phase asymptotics}\label{sec:amp}
\subsection{Forced normal splitting and radial regularization}
Write $L^2_s=\{a:\ee^{st}a\in L^2(\R)\}$. The inverses of $E+j-\ii\beta_i$ for $j\ge1$ on $L^2_s$, $s>-j$, are the future integrals
\begin{equation}\label{eq:future}
 (E+j-\ii\beta_i)^{-1}g(t)=\int_0^\infty \ee^{-(j-\ii\beta_i)x}g(t+x)\dd x.
\end{equation}
After conjugating by $\ee^{st}$ the kernel has $L^1$ norm $1/(j+s)$. Higher inverse powers have the additional factor $x^{l-1}/(l-1)!$ for power $l$. These inverses are unique by Fourier multiplication and consistent on intersections of weighted spaces. In the following, $D_j(E)=\mathsf P(E+j)$ denotes the normal polynomial evaluated at a shifted argument.

For $s_0=-1/3$, set $a_e=u_0$, $a_o=(u_1-u_{-1})/2$, $f=Au$. Define the forced sequence by $w_0=0$, $w_1=w_{-1}=2D_1(E)^{-1} f_0/a$, $w_{\pm2}=4D_2(E)^{-1}f_{\pm1}/a$ and the recurrence \eqref{eq:rec} thereafter. Define homogeneous transfers $K_{e,0}=1$ and $K_{o,1}=1,K_{o,-1}=-1$, with opposite parities zero; on positive modes $K_{m+2}=-D_{-m}(E)K_m/D_{m+2}(E)$ and the negative branch has even or odd sign as appropriate. The low equations and uniqueness of the future inverses give
\begin{equation}\label{eq:split}
 u_m=w_m+K_{e,m}(E)a_e+K_{o,m}(E)a_o
\end{equation}
modewise on $L^2_{s_0}$. This splitting does not assert that the two pieces separately belong to the full maximal graph.

In fact the forced part lies in unweighted cylinder $H^1$. The forcing is in $L^2_0\cap L^2_{s_0}$ by its one-sided support. The same future inverses define the modes consistently at weight zero. There $|D_{-m}|=|D_m|$ at every frequency because the roots are purely imaginary, so iteration gives $|D_m\widehat w_{\pm m}|\le4\sum_{j=0}^{m-1}|\widehat f_{\pm j}|$. For $m\ge1$, $|D_m|\gtrsim 1+\xi^2+m^2$. The forward Hardy matrix, reindexed by $k=j+1$, is $m^{-1}\mathbf1_{1\le k\le m}$. Its $\ell^2$ norm is bounded by Schur weights $k^{-1/2}$ and $m^{-1/2}$, with row bound 2 and column bound 3, by comparison with the integrals of $x^{-1/2}$ and $x^{-3/2}$. This includes the forcing mode zero. It follows that $\norm w_{H^1}\le C\norm f_2$. For compact smooth amplitudes the homogeneous part is also unweighted $H^1$: at weight zero its transfer modulus telescopes to $|D_k|/|D_m|$ for parity anchor $k=0$ or 1 and $m>0$. Thus $\sum_m(1+\xi^2+m^2)|K_m|^2\lesssim R_f^3$ (by integral comparison, including the zero mode). We will not need full-graph membership of this untapered homogeneous field.

Let $J_\epsilon(t)=\epsilon^{-1}J(t/\epsilon)$ for $J\in C_c^\infty((0,1))$, $J\ge0$, $\int J=1$, $0<\epsilon\le1$. Define $u_\epsilon=J_\epsilon*u$. This one-sided convolution preserves the late-half-cylinder support exactly. Since $A$ and $B$ are translation invariant in $t$,
\[
 Au_\epsilon=J_\epsilon*Au,\quad rBu_\epsilon=(\ee^{-y}J_\epsilon(y))*rBu,\quad ru_\epsilon=(\ee^{-y}J_\epsilon(y))*ru.
\]
Translation continuity proves convergence in \eqref{eq:endgraph}. For fixed $\epsilon$, every $E^j u_\epsilon$ belongs to the graph by replacing $J_\epsilon$ by its signed derivative of order $j$. Weighted regularity on the $s_0$ line and all finite radial derivatives follow from the compact convolution. In particular $rE^2 E^j u_\epsilon$ is in $L^2$, and then $rT^2 E^j u_\epsilon\in L^2$ follows from the exact constant-coefficient $B$ relation. None of these additional derivative bounds is required to be uniform in $\epsilon$.

\subsection{A uniform joint-frequency gamma estimate}\label{sec:gamma}
Consider one parity $k=0$ or 1, $m=k+2l>0$. For $s\in I=[-1/3,-1/6]$, put $z_s=s-\ii\xi$, $Z_i=z_s-\ii\beta_i$, $d_s=2+Z_1+Z_2$, $q=\operatorname{Re}d_s=2+2s$. The transfer symbol and its normalized limit are
\begin{align}
 K_m(z_s)&=(-1)^l\prod_{i=1}^2\frac{((k-Z_i)/2)_l}{((k+2+Z_i)/2)_l},\label{eq:km}\\
 c_k(z_s)&=2^{d_s}\prod_{i=1}^2\frac{\Gamma((k+2+Z_i)/2)}{\Gamma((k-Z_i)/2)}.\label{eq:ck}
\end{align}
The function $c_k$ and its inverse are holomorphic in $-1<\operatorname{Re} z_s<0$; all gamma arguments have positive real parts. The elementary product calculation in \eqref{eq:products} applies on $I$ as well: the derivative and parity-sum bounds there hold for $|s|\le1$, independent of the Schur estimate. Passing from the high anchors 2 and 3 to 0 and 1 uses the finite factors $-D_0/D_2$ and $-D_{-1}/D_3$, whose moduli are bounded above and below on $I$. Include $m=1$ directly. This yields $|K_m|\asymp R_f^q/(m+R_f)^q$. Fixed-frequency gamma asymptotics give $H_m=(-1)^l m^{d_s}K_m\to c_k$. Taking the fixed-frequency limit in the two-sided product envelope gives $|c_k|\asymp R_f^q$ with the same constants, without a simultaneous-frequency Stirling expansion.

\begin{lemma}[Phase-retaining remainder]\label{lem:gamma}
Uniformly for $s\in I$, $\xi\in\R$, and the positive modes of either parity,
\begin{equation}\label{eq:gamerr}
 \big|K_m-(-1)^l m^{-q+\ii(2\xi+\beta_1+\beta_2)}c_k(z_s)\big|
 \le C m^{-q}R_f^q\min(1,R_f^3/m^2).
\end{equation}
\end{lemma}
\begin{proof}
Let $w_i=1+Z_i$, $M=\max(1,|w_1|,|w_2|)\le C R_f$, and $n=m+1$. The normalized consecutive ratio is exactly
\[
 \frac{H_{m+2}}{H_m}=\left(\frac{n+1}{n-1}\right)^{d_s}\prod_i\frac{n-w_i}{n+w_i}.
\]
For $m\ge2M$ expand the logarithms of these near-unit factors by convergent series. The increment is $2\sum_{j\ge0}(d_s-w_1^{2j+1}-w_2^{2j+1})/((2j+1)n^{2j+1})$. The first term vanishes, since $d_s=w_1+w_2$. Thus the increment is bounded by $CM^3/n^3$. Summing over $m,m+2,\ldots$ gives a logarithm of $H_m/c_k$ of magnitude at most $CM^3/m^2$ by convergence to the fixed-frequency limit. For $m\ge C' M^{3/2}$ the exponential estimate gives the same bound for $H_m/c_k-1$. Elsewhere use the uniform envelope and $|c_k|\asymp R_f^q$, increasing the constant. Combining both bounds proves \eqref{eq:gamerr}. No choice of a global logarithm of $H_m$ is needed. The even inverse-power gamma expansion at fixed frequency is classical \cite[\S5.11(iii)]{DLMF}; here the recurrence controls the coupled mode/frequency range.
\end{proof}

\begin{lemma}[Consistency by finite inverse transfers]\label{lem:inverse-consistency}
On the closed strip of weights $I=[-1/3,-1/6]$, the physical inverse of $c_k(E)$, defined on each $L^2_s$ by the multiplier $c_k(s-\ii\xi)^{-1}$ after conjugating by $\ee^{st}$, agrees on intersections of any two such spaces. More precisely, if $m=k+2l>0$, let $H_m(z)=(-1)^l m^{2+2z-\ii(\beta_1+\beta_2)}K_m(z)$. For fixed $\beta_i$, uniformly in $s\in I$, the conjugated inverse multipliers satisfy
\begin{equation}\label{eq:inverse-rate}
 \sup_{\xi\in\R}|H_m(s-\ii\xi)^{-1}-c_k(s-\ii\xi)^{-1}|\le C m^{-2q/3}\le C m^{-8/9},\qquad q=2+2s.
\end{equation}
\end{lemma}
\begin{proof}
The two-sided product estimate in \eqref{eq:products} extends to $I$ by exactly the displayed logarithmic sum proof there: the bound $|s|\le1$ and the uniform $O(j^{-2})$ remainder are sufficient, independently of the Hardy step. In passing from the high anchors 2 and 3 to 0 and 1, the finite ratios $-D_0/D_2$ and $-D_{-1}/D_3$ have moduli bounded above and below by positive constants, because $s$ stays away from every integer. Include $m=1$ directly. Thus
\[
 |K_m(s-\ii\xi)|\asymp \frac{R_f^q}{(m+R_f)^q},\qquad
 |H_m(s-\ii\xi)^{-1}|\le C(R_f^{-1}+m^{-1})^q.
\]
When $R_f\le m^{2/3}$, the lower bound for $H_m$ is $cR_f^q$; Lemma~\ref{lem:gamma} and the bound for $c_k$ then give a reciprocal difference at most $C R_f^{3-q}/m^2\le C m^{-2q/3}$. When $R_f>m^{2/3}$ the sum of the two reciprocal bounds gives the same result. This proves \eqref{eq:inverse-rate}.

For finite $m$, the inverse of \eqref{eq:km} is a product, apart from $(-1)^l$, of factors
\[
 \frac{k+2+2j+z-\ii\beta_i}{k+2j-z+\ii\beta_i}
 =-1+\frac{2k+2+4j}{k+2j+\ii\beta_i-z},\qquad 0\le j<l.
\]
With $\alpha=k+2j+\ii\beta_i$, the operator $(\alpha-E)^{-1}$ is the backward integral
\[
 g\longmapsto\int_0^\infty \ee^{-\alpha x}g(t-x)\dd x.
\]
Its weighted $L^2_s$ bound is $(\operatorname{Re}\alpha-s)^{-1}$ by the $L^1$ kernel bound after weighting, finite even when $\operatorname{Re}\alpha=0$. These operators agree on weighted intersections: truncating the kernel gives the same local function and converges in both weighted norms. The composition implementing $K_m(E)^{-1}$ (including its sign), followed by the physical translation $g(t)\mapsto g(t+2\log m)$ with scalar factor $(-1)^l m^{-2+\ii(\beta_1+\beta_2)}$ implements $H_m(E)^{-1}$ on both lines. This follows from $E=-\partial_t$ and the Fourier convention above; repeated poles require no special case. By \eqref{eq:inverse-rate} these same operators converge strongly (in fact in operator norm on each weighted space) to the corresponding inverse of $c_k(E)$. For clarity, write $g\in L^2_{s_1}\cap L^2_{s_2}$ and denote the two limits by $v_i=c_k(E)^{-1}g$ computed on the respective lines, $i=1,2$. On any compact interval $K\subset\R$, the same finite physical output $v_m=H_m(E)^{-1}g$ satisfies
\[
 \norm{v_m-v_i}_{L^2(K)}\le C_K m^{-8/9}\norm{\ee^{s_i t}g}_2.
\]
Indeed $\ee^{-s_i t}$ is bounded on $K$, and \eqref{eq:inverse-rate} applies to the weighted norm. Hence the two unweighted local limits coincide on each $K$, and therefore as physical functions almost everywhere. The inverse consistency follows without contour deformation.
\end{proof}

\section{Recovery at the critical weight}\label{sec:critical}
The normal transfers contain two kinds of information: polynomial decay in the angular index and a radial translation. The latter cannot be discarded when summing at the critical weight. For one amplitude $a$ set $a_s=\ee^{st}a$ and define
\[
 b_s=\mathcal F^{-1}[c_k(s-\ii\xi)\widehat a_s(\xi)],\qquad
 k_m=K_m(E)a.
\]
The leading field and error are
\begin{equation}\label{eq:leading}
 k_m^0(t)=(-1)^l m^{-q+\ii(\beta_1+\beta_2)}\ee^{-st} b_s(t+2\log m),\qquad e_m=k_m-k_m^0.
\end{equation}
For the inverse Fourier convention used above, multiplication by  $\ee^{\pm\ii h\xi}$ corresponds to the translation $g(t\pm h)$. Here $h=2\log m$. In the proof of Lemma~\ref{lem:onesided} the normalized high modes use the minus sign, so their supports move to the right; in \eqref{eq:leading} the leading field uses the plus sign, so the amplitude is sampled at $t+2\log m$. These are different operations, not a change of convention. From Lemma~\ref{lem:gamma} and Plancherel, for $p=0,1,2$,
\begin{equation}\label{eq:errL2}
 \norm{\ee^{st}E^p e_m}_2^2\le C m^{-2q}\int R_f^{2q+2p}\min(1,R_f^6/m^4)|\widehat a_s|^2\dd\xi.
\end{equation}

\begin{lemma}[Critical recovery]\label{lem:recovery}
Let $u$ be end-localized maximal, with $rT^2u\in L^2$ and both $a_{s_0}\in H^{25/12}$ at $s_0=-1/3$. At $s_c=-1/6$ the two amplitudes satisfy
\begin{equation}\label{eq:recovery}
 \sum_{a=a_e,a_o}\norm{a_{s_c}}_{H^{5/3}}
 \le C\left(\norm{rT^2u}_2+\norm{Au}_2+\sum_{a=a_e,a_o}\norm{a_{s_0}}_{H^{25/12}}\right).
\end{equation}
In particular these hypotheses hold for each fixed radially regularized vector $u_\epsilon$ and its finite radial derivatives.
\end{lemma}
\begin{proof}
At $s=s_0$ set $J_m=[\log m,\log m+3\log 2]$. On $J_m$ we have $rm^2\ge m/8$. The forced part in \eqref{eq:split} lies in $H^1$. It follows that, for the positive modes of either parity, $\sum_m m^2\norm{k_m}_{L^2(J_m)}^2\le C(\norm{rT^2u}_2^2+\norm{Au}_2^2)$. For the error, removal of the weight in \eqref{eq:errL2} costs at most $Cm^{-2s_0}$ after squaring, in addition to the factor $m^2$. Since $q_0=4/3$, $2-2s_0-2q_0=0$. The summed error is bounded by
\[
 C\int R_f^{2q_0}\Big(\sum_{m\ge1}\min(1,R_f^6/m^4)\Big)|\widehat a_{s_0}|^2\dd\xi.
\]
Splitting at $N=\lceil R_f^{3/2}\rceil$ and bounding the tail by $\int_N^\infty x^{-4}\dd x$ gives the elementary inequality
\begin{equation}\label{eq:sum}
 \sum_{m\ge1}\min(1,R_f^6/m^4)\le\tfrac73 R_f^{3/2}.
\end{equation}
The right-hand side of the previous integral is controlled by $H^{q_0+3/4}=H^{25/12}$. We have therefore also bounded $\sum_m m^2\norm{k_m^0}_{L^2(J_m)}^2$.

In this last expression change variables to $y=t+2\log m$. The new band has endpoints $3\log m$ and $3\log m+3\log 2$. The remaining weight satisfies the explicit identity and bounds
\[
 m^{2-2q_0}\ee^{-2s_0t}=\ee^{2(t-\log m)/3}\in[1,4]\qquad(t\in J_m).
\]
Writing $M=\ee^{y/3}$, the eligible integers satisfy $M/2\le m\le M$. For either parity the number of such integers is at least $M/4-1\ge M/8$ when $M\ge8$, by counting points with spacing two. Tonelli's theorem gives the weighted tail estimate $\ee^{y/6}b_{s_0}\in L^2$ on the late half-line; on the complementary half-line this follows from $b_{s_0}\in L^2$. Thus $b=\ee^{-s_0t}b_{s_0}$ lies in $L^2_{s_0}\cap L^2_{s_c}$.

It remains to transfer the conclusion from $b$ to the original amplitude. Lemma~\ref{lem:inverse-consistency} identifies the physical outputs of the inverse multiplier on the two weighted lines. The inverse on $s_0$ recovers $a$; on $s_c$ its symbol is $O(R_f^{-5/3})$, giving the asserted $H^{5/3}$ bound. This proves \eqref{eq:recovery}. The hypotheses for $u_\epsilon$ were established in Section~\ref{sec:amp}, and apply as well to $E^j u_\epsilon$.
\end{proof}

\section{Critical synthesis and graph closure}\label{sec:closure}
Fix a smooth taper $W(x)$ equal to one for $0\le x\le1$ and zero for $x\ge2$, with $0\le W\le1$. Fix an outer cutoff $\psi(t)$, zero before $T_1-1$ and one for $t\ge T_1$, with $T_1$ sufficiently late. For each pair of amplitudes, put $k_m=K_{e,m}(E)a_e+K_{o,m}(E)a_o$ and define the synthesized field
\begin{equation}\label{eq:lift}
 V_m(t)=\psi(t)W(|m|\ee^{-t})k_m(t),\qquad W(0)=1.
\end{equation}
The sum is locally finite in angular modes, since on any bounded $t$ interval only finitely many $W(|m|\ee^{-t})$ are nonzero. The taper is applied \emph{after} the homogeneous recurrence has been imposed. We first prove a graph bound for this synthesis, without assuming the main closure result.

\begin{lemma}[Critical lift]\label{lem:lift}
For $s=s_c=-1/6$ and $a_{e,s},a_{o,s}\in H^2(\R)$, the field \eqref{eq:lift} satisfies
\begin{equation}\label{eq:liftbound}
 \norm V_G+\norm{(1-W)k}_{H^1(t\ge T_1)}\le C\sum_{a=a_e,a_o}\norm{a_s}_{H^2},\qquad V\in\Dmin.
\end{equation}
Moreover the exponent $2$ is sharp for a uniform bound of this synthesis on arbitrary amplitudes in inhomogeneous radial Sobolev spaces: for either parity separately, no $H^\sigma$ bound with $\sigma<2$ controls $\norm V_G$ for all smooth compactly supported weighted amplitudes.
\end{lemma}
\begin{proof}
By linearity it suffices to estimate one parity and its positive and negative modes. We first bound the three terms in \eqref{eq:endgraph} and the complementary $H^1$ norm. On the late region the $rB$ output for $m\ge1$ is bounded in absolute value by a constant times $\sum_{p=0}^2 rm^{2-p}|E^p k_m|$ on $t\ge\log m-\log 2$, including derivatives of the taper. The same or a stronger bound holds for $rV$ and its first derivatives. For $m=0$, $k_0=a_e$ and $W_0=1$: its inactive and weighted $H^1$ outputs are controlled by $\ee^{-(1+s)t}$ times the weighted amplitude and its first two derivatives, which is bounded on the late support since $1+s>0$. The outer collar involves finitely many modes and is controlled by weighted radial $H^2$.

For the active $A$ channel use the exact recurrence \eqref{eq:rec} before separating leading and error terms. At output $n$ the homogeneous contributions with input indices $m=n\pm1$ cancel when both tapers are replaced by $W(|n|r)$. The remaining terms are multiples of
\[
 \psi(W_m-W_n)\mathsf P(E+\ell)k_m+[\mathsf P(E+\ell),\psi W_m]k_m,
 \quad W_m=W(|m|r),\quad |\ell|=|m|,
\]
with the appropriate sign of $\ell$. For large $m$ these terms occur only on $|t-\log |m||\le C_1$, where $|W_m-W_n|\le C/|m|$ and the first two derivatives of $W_m$ are bounded. The commutator with a scalar $h$ is
\[
 [\mathsf P(E+\ell),h]k=2(Eh)Ek+[E^2h+(2\ell-\ii(\beta_1+\beta_2))Eh]k.
\]
Thus the active magnitude is bounded by $C\sum_{p=0}^2 |m|^{1-p}|E^p k_m|$ there. The same estimate with $p\le1$ bounds the complementary $H^1$ norm for $T_1\le t\le\log|m|$ (on the support of $1-W_m$). For the finitely many low input and output modes (including $m=0$), the active recurrence cancels exactly once all their tapers and $\psi$ equal one; their remaining active and complementary terms are supported in bounded $t$ intervals. They and the outer collar have bounds from the finite transfers on the weighted line. No $m^2$ term lacking taper cancellation has been retained in the active bound.

Only the terms with no radial derivative require the phase-sensitive decomposition. In the terms of derivative order $p=1,2$, use the full transfer directly. In the inactive region $r\ee^{-st}\le C m^{-1-s}$, and in the active or complementary region $\ee^{-st}\le C m^{-s}$. The squared sum of the corresponding output bounds is therefore at most
\begin{equation}\label{eq:directliftder}
 C\int R_f^{2p}\sum_{m\ge1}m^{2-2p-2s}\min\{1,(R_f/m)^{2q}\}|\widehat a_s(\xi)|^2\dd\xi,
\end{equation}
using the uniform transfer estimate, with $q=5/3$ and $s=-1/6$. For $p=1$ the sum is $\sum m^{1/3}\min(1,(R_f/m)^{10/3})\le 4R_f^{4/3}$: split at $N=\lceil R_f\rceil\le2R_f$, bound the prefix by $N^{4/3}$ and the tail by $R_f^{10/3}/(2N^2)$. For $p=2$ the sum is at most $\sum m^{-5/3}\le5/2$. Thus \eqref{eq:directliftder} is controlled by the $H^2$ norm squared in both cases. These estimates include the derivatives of the taper, since those factors were already incorporated in the output bounds above.

For the terms with $p=0$, decompose into the leading field \eqref{eq:leading} and its remainder. The leading contribution in the inactive region, after undoing the weight and translating to $y=t+2\log m$, is bounded by the integral of $|b_s(y)|^2$ times
\[
 \ee^{-5y/3}\sum_{1\le m\le(2\ee^y)^{1/3}}m^4.
\]
For $M=(2\ee^y)^{1/3}\ge1$, the sum is at most $M^5$, since there are at most $M$ summands, each at most $M^4$. The displayed weight is therefore at most $2^{5/3}$; for $M<1$ the sum is zero. The active transition band gives instead
\[
 \ee^{y/3}\sum_{c\ee^{y/3}\le m\le C_2\ee^{y/3}}m^{-2},
\]
which is at most $2/c$ for all $y$ (apart from the common multiplicative constant in the output estimate). In fact, if $a=c\ee^{y/3}\ge1$ and $n=\lceil a\rceil$, then $\sum_{m\ge n}m^{-2}\le n^{-2}+n^{-1}\le2/a$. If $a<1$, use $\sum_{m\ge1}m^{-2}\le2$ and $\ee^{y/3}<1/c$. The complement uses the same bound with $c=1$. These bounds retain the critical shell overlap. Since $\norm{b_s}_2\le C\norm{a_s}_{H^{5/3}}$, the leading terms are controlled by $H^2$ as well.

For the remainder, \eqref{eq:errL2} with $p=0$ and the same removal of weights give the squared bound
\begin{equation}\label{eq:lifterror}
 C\int R_f^{10/3}\left(\sum_{m\ge1}m^{-1}\min(1,R_f^6/m^4)\right)|\widehat a_s|^2\dd\xi.
\end{equation}
The function $x^{-1}\min(1,R_f^6/x^4)$ is decreasing on $[1,\infty)$. Comparing the sum with its first term plus the integral, split at $x=R_f^{3/2}$ to obtain
\[
 \sum_{m\ge1}m^{-1}\min(1,R_f^6/m^4)
 \le 1+\tfrac32\log R_f+\tfrac14\le2+\tfrac32\log R_f.
\]
Since $R_f\ge1$, this is bounded by $C_\varepsilon R_f^{2\varepsilon}$ for every $\varepsilon>0$. Thus the zero-derivative remainder in \eqref{eq:lifterror} is controlled by $H^{5/3+\varepsilon}$, in particular by $H^2$, without requiring a derivative of the leading remainder. This improvement does not change the required $H^2$ for the full synthesis. The three end-graph terms and the complementary $H^1$ norm are now bounded as stated. The converse criterion in \eqref{eq:endgraph} gives maximal membership. These estimates use the same transfer and taper for all amplitudes; no change of the graph or the differential expressions is involved.

Finally, choose compact smooth $a_{s,n}$ converging to $a_s$ in $H^2(\R)$, using the usual density of compact tests in the inhomogeneous Sobolev space, and undo the weight. The estimates above are linear norm estimates, so they apply to differences of synthesized fields; no assertion of uniform boundedness of scalar cutoffs in the original graph is needed. For such amplitudes the rational transfer operators have poles only at $-j+\ii\beta_i$ with $j\ge1$ and numerator degree no larger than denominator degree. Partial fractions express each as a multiple of the identity and finitely many future integral powers from \eqref{eq:future}. In particular the right endpoint of support is preserved: if the amplitude is zero for $t>M$, every transfer vanishes for $t>M$. This does not assert preservation of the left endpoint. The resulting field $V_n$ in \eqref{eq:lift} is zero outside a bounded $t$ interval common to all its modes for each fixed $n$, by $\psi$ and the right support property. More explicitly, choose $M_n\ge T_1$ to be a common right bound for the two amplitudes for this fixed $n$. The support lies in $[T_1-1,M_n]$, and $W(|m|\ee^{-t})\ne0$ there requires $|m|<2\ee^{M_n}$. Thus only finitely many angular modes occur, and each is smooth by the future integrals. Neither preservation of the left endpoint by the transfers nor a right bound independent of $n$ is required. Therefore $V_n$ is already in $C_c^\infty$ in the end chart; at infinity its unitary pullback has the same compact-test property. The proven bound gives $V_n\to V$ in the common graph. This proves $V\in\Dmin$.

For sharpness fix a nonzero smooth compact bump $\varphi$ strictly inside a late bounded interval on which $\psi=1$ and $W(k\ee^{-t})=1$, with $k=0$ or $1$ the anchor of the chosen parity. Take $a_s^{(N)}=\varphi(t)\ee^{\ii Nt}$ for that parity and zero for the other. Its $H^\sigma$ norm is $O(N^\sigma)$ for $0\le\sigma<2$ (and bounded for $\sigma<0$). The anchor output of $rB V^{(N)}$ is exactly $rB_k(\ee^{-st}\varphi\ee^{\ii Nt})$ on this interval; $B_k$ is the constant-coefficient operator with leading radial part $-E^2/2$. The product rule shows that the coefficient of $N^2$ in this output is $r\ee^{-st}\varphi/2$, nonzero in $L^2$, and the remaining terms are $O(N)$ there. Orthogonality of the modes and \eqref{eq:endgraph} yield $\norm{V^{(N)}}_G\ge c N^2$ for all large $N$. The contradiction proves sharpness. This is sharpness of the specified bounded synthesis, not a necessary global amplitude regularity theorem for every maximal vector.

\end{proof}

\subsection{Completion of Theorem~\ref{thm:core}}
Let $u$ be an arbitrary localized maximal vector. For a fixed $\epsilon$ use $u_\epsilon$ from Section~\ref{sec:amp}. Apply Lemma~\ref{lem:recovery} to $E^j u_\epsilon$ for $j=0,1$; all the hypotheses hold by the translation-invariant graph identities. The amplitudes of these derivatives are $E^j a_\epsilon$, since mode extraction commutes with $E$. Consequently $\ee^{s_ct}E^j a_\epsilon\in H^{5/3}$, $j=0,1$. Conjugating $E$ to $s_c-\partial_t$ and comparing Fourier weights gives $\ee^{s_ct}a_\epsilon\in H^{8/3}\subset H^2$. No uniform bound in $\epsilon$ at this weight is needed. A single radial regularization suffices.

Use the critical lift \eqref{eq:lift} for these amplitudes. For $t\ge T_1$, the difference $u_\epsilon-V$ is $w+(1-W)k$ by \eqref{eq:split}, hence is unweighted cylinder $H^1$ there. On the remaining compact collar it is also $H^1$ by local regularity and the locally finite synthesis. It is a maximal vector, since both $u_\epsilon$ and $V$ are. For an end-localized full-maximal vector $v$ in unweighted cylinder $H^1$, ordinary cutoffs equal to one up to $L$, zero after $2L$, with derivatives $O(L^{-1})$ and $O(L^{-2})$, converge in the graph: the commutators with $A$ and $rB$ are first order with the indicated bounds, and the uncommuted tails tend to zero in \eqref{eq:endgraph}. The weighted $H^1$ term is controlled similarly. Compact-interior graph density proved in Section~\ref{sec:local} finishes the approximation. Thus $u_\epsilon-V\in\Dmin$, and Lemma~\ref{lem:lift} gives $V\in\Dmin$. Letting $\epsilon\to0$ in the graph proves minimal membership for the original localized $u$.

For a general maximal $u$, partition it into one compact interior part and three end parts with compact transition supports. Interior $H^1$ regularity ensures the commutator outputs in those transitions are $L^2$. The compact part and each of the three end parts have just been proved minimal, with the unitary infinity chart included. Hence $u\in\Dmin$. Closedness of the distributional graph gives the reverse inclusion. This proves Theorem~\ref{thm:core}.

\section{Why scalar radial cutoffs may fail}\label{sec:obstruction}
We prove Theorem~\ref{thm:cut} for the original zero chart at $\rho=0$. In this case $\mathsf P(X)=X^2$, $a=1$, and $B=-(E^2-T^2)/2-E-1$. Take a smooth even-parity amplitude $a_e(t)=\ee^{t/6}/(1+t)$ for $t\ge12$, extended smoothly to vanish sufficiently far to the left, and zero odd amplitude. (The term ``even'' refers to the angular modes, not the radial function.) The critical weighted amplitude belongs to every finite-order Sobolev space. Construct $V$ by \eqref{eq:lift}; Lemma~\ref{lem:lift} gives $V\in\Dmin$, and it is locally smooth.

For all $t\ge L$ with $L$ sufficiently large, the modes $V_0=a_e$ and $V_2=k=-E^2(E+2)^{-2}a_e$ have no taper, and $(AV)_1=0$ by the normal recurrence. Put $\lambda=1/6$, $U=1+t$. In this tail the future integrals give
\[
 k(t)=-\int_0^\infty x\ee^{-2x}a_e''(t+x)\dd x,\qquad
 (E+2)k(t)=-\int_0^\infty \ee^{-2x}a_e''(t+x)\dd x.
\]
Because $a_e'/a_e=\lambda-1/U\ge\lambda/2$ and $0<a_e''/a_e=\lambda^2-2\lambda/U+2/U^2\le\lambda^2$, while $a_e(t+x)/a_e(t)\le\ee^{\lambda x}$, these imply $-a_e/121\le k\le0$ (use $\lambda^2/(2-\lambda)^2=1/121$). Set $S=a_e+k$ and $B_1=Ea_e+(E+2)k$. Then
\[
 (120/121)a_e\le S\le a_e,\qquad B_1\le-\lambda a_e/2,\qquad c(t)=-2B_1/S\ge\lambda.
\]

Let $\chi$ be any smooth scalar cutoff as in the theorem, possibly nonmonotone or complex, and put $F=\chi'$. Its derivative has compact support in $[L,\infty)$ and $\int F=-1$. The exact product rule in the first positive output mode gives, on this half-line,
\[
 [A(\chi V-V)]_1=\tfrac14 S(F'+cF).
\]
Define $g(t)=\int_t^\infty\exp(-\int_t^y c(x)\dd x)\dd y$. It satisfies $-g'+cg=1$ and $0<g\le6$; differentiating the integral is justified locally by continuity of $c$ and the positive lower bound. Integration by parts, with $F$ compactly supported and zero at $L$, gives $\int_L^\infty g(F'+cF)=-1$. Cauchy--Schwarz in this one angular output yields
\[
 \norm{A(\chi V-V)}_2\ge\frac1{4\norm{g/S}_{L^2(L,\infty)}}.
\]
Now $g/S\le(121/20)(1+t)\ee^{-t/6}$ and
\[
 \int_L^\infty(1+t)^2\ee^{-t/3}\dd t=\ee^{-L/3}[3(L+1)^2+18(L+1)+54].
\]
This is precisely \eqref{eq:cutbound}. The right-hand side diverges as $L\to\infty$. The equivalence \eqref{eq:endgraph} proves the claimed divergence in the original graph norm. Each $\chi V$ is itself compact smooth by its bounded radial support and the angular taper, so there is no contradiction with Theorem~\ref{thm:core}; the obstruction concerns the special family of scalar truncations of this particular vector.

For the successful approximation take a fixed smooth cutoff $\eta$ equal to one on $[-1,1]$ and zero outside $[-2,2]$, and set $a_{s,n}(t)=\eta(t/n)a_s(t)$ at $s=-1/6$. On the late tail $a_s=(1+t)^{-1}$. For $j=0,1,2$, the $L^2$ norm of the $j$th derivative of $(1-\eta(t/n))a_s$ is $O(n^{-j-1/2})$, by the power-tail integral and the cutoff derivative bounds on $[n,2n]$. It follows that $\norm{a_{s,n}-a_s}_{H^2}\le C n^{-1/2}$. Synthesizing these amplitudes gives the compact smooth approximants in Lemma~\ref{lem:lift}, with $\norm{V_n-V}_G\le C n^{-1/2}$. This is an approximation rate indexed by amplitude support, not a computational-complexity bound; the number of angular modes allowed by the taper can grow exponentially with that support. Theorem~\ref{thm:cut} is proved.

\subsection{Sharp projected error, even under monotone truncation}
The first angular output admits a more precise statement. In the following, $L$ is sufficiently late for the preceding tail formulas to hold. Write $h=g/S$ and $H_L=\norm{h}_{L^2(L,\infty)}$. Let $\mathcal C_L$ be the smooth real cutoffs equal to one on $t\le L$, zero eventually, nonincreasing, and taking values in $[0,1]$.
\begin{lemma}[Sharp projected cutoff error]\label{lem:sharp-cut}
For the state of Theorem~\ref{thm:cut},
\begin{equation}\label{eq:sharp-cut}
 \inf_{\chi\in\mathcal C_L}\norm{[A(\chi V-V)]_1}_2
 =\frac1{4H_L}
 =\frac{\ee^{L/6}}{11\sqrt3(L+1)}\bigl(1+O((L+1)^{-1})\bigr).
\end{equation}
The same infimum holds without the sign, monotonicity, or reality restrictions. It is not attained by an eventually zero cutoff. For the projection onto the two modes $-1,1$ the infimum is $\sqrt2$ times \eqref{eq:sharp-cut}. No optimality assertion is made for the other outputs or the full graph norm.
\end{lemma}
\begin{proof}
The preceding integration by parts gives the lower bound $1/(4H_L)$ even for complex cutoffs without monotonicity. To prove sharpness with the sign restriction, solve a first-order equation on the half-line with zero initial value. Specifically let
\begin{equation}\label{eq:opt-deriv}
 F_L(t)=-\frac1{H_L^2}\int_L^t
 \exp\left(-\int_v^t c(x)\dd x\right)\frac{g(v)}{S(v)^2}\dd v.
\end{equation}
Then $F_L(L)=0$, $F_L<0$ on $(L,\infty)$, and $S(F_L'+cF_L)=-h/H_L^2$. Tonelli's theorem and the definition of $g$ give
\[
 \int_L^\infty(-F_L(t))\dd t
 =H_L^{-2}\int_L^\infty \frac{g(v)^2}{S(v)^2}\dd v=1.
\]
The noncompact relaxed cutoff $1+\int_L^t F_L$ therefore decreases from one to zero. To approximate it in the required class, multiply $F_L$ by smooth nonnegative cutoffs $\vartheta_{\epsilon,T}$ bounded by one, zero on $t-L\le\epsilon$ and on $t\ge T+1$, and one on $2\epsilon\le t-L$ and $t\le T$. Near $L$, $F_L=O_L(t-L)$, $S$ is bounded, and the derivative of the left taper is $O(\epsilon^{-1})$. Thus the $L^2$ norm of the left derivative error $S\vartheta'_{\epsilon,T}F_L$ is $O_L(\sqrt\epsilon)$. At infinity $F_L(t)=O_L(\ee^{-\lambda t})$: use $c\ge\lambda$ in \eqref{eq:opt-deriv} and $g/S^2\le C(1+t)^2\ee^{-2\lambda t}$. In particular $SF_L=O_L((1+t)^{-1})$ lies in $L^2$ and the right derivative error tends to zero. Dominated convergence then gives $S((\vartheta F_L)'+c\vartheta F_L)\to-h/H_L^2$ in $L^2$, while $\int\vartheta F_L\to-1$. Normalize the truncated derivative to integral $-1$ by a positive scalar and integrate it starting at value one. Each resulting cutoff lies in $\mathcal C_L$. Its projected output tends to the lower bound. Equality for an eventually zero cutoff would force $S(F'+cF)=-h/H_L^2$ by the equality case of Cauchy--Schwarz, impossible since the left side is compactly supported and $h>0$ throughout the tail. Evenness of the angular field and the reflected recurrence give equal outputs at $n=1$ and $n=-1$; hence the pair claim.

For the constant, put $U=1+t$. The ratio $a_e(t+x)/a_e(t)=\ee^{\lambda x}U/(U+x)$ and $a_e''/a_e=\lambda^2-2\lambda/U+2/U^2$ yield $a_e''(t+x)/a_e(t)=\ee^{\lambda x}(\lambda^2+O((1+x)/U))$, uniformly for $x\ge0$. Integrating against the two exponentially decaying future kernels gives
\[
 \frac{k}{a_e}=-\frac1{121}+O(U^{-1}),\quad
 \frac{B_1}{a_e}=-\frac2{11}+O(U^{-1}),\quad
 \frac{S}{a_e}=\frac{120}{121}+O(U^{-1}).
\]
Thus $c=11/30+O(U^{-1})$, and bounding it uniformly on $[t,\infty)$ in the defining integral gives $g=30/11+O(U^{-1})$. Hence $h=(121/44)U\ee^{-t/6}(1+O(U^{-1}))$. Using the preceding exact tail integral yields \eqref{eq:sharp-cut}.
\end{proof}

\begin{remark}[Limiting optimal profile]\label{rem:profile}
The relaxed cutoff $\chi_L^*(L+x)=1+\int_L^{L+x}F_L(t)\dd t$ converges uniformly for $x\ge0$ to
\begin{equation}\label{eq:profile}
 11\ee^{-x/3}-10\ee^{-11x/30}.
\end{equation}
Indeed $c(L+x)\to c_\infty=11/30$, $S(L+x)/S(L)\to\ee^{\lambda x}$ locally uniformly, and $H_L^2 S(L)^2\to(2\lambda c_\infty^2)^{-1}$ by the proved asymptotics. Thus the forcing $g(L+x)/(S(L+x)^2H_L^2)$ tends to $2\lambda c_\infty\ee^{-2\lambda x}$. The integral \eqref{eq:opt-deriv} gives pointwise convergence of $-F_L(L+x)$ to $(11/3)(\ee^{-x/3}-\ee^{-11x/30})$. Both this density and every prelimit density are nonnegative with integral one. Dominated convergence applied to their pointwise minima gives convergence in $L^1$, hence uniform convergence of the integrated cutoffs. The limiting profile refers to the relaxed minimizer, or to sufficiently accurate monotone approximants, not an attained compact-cutoff optimum.
\end{remark}

\section{Direct integrals and scope of the result}\label{sec:integral}
\begin{corollary}[Measurable parameter extension]\label{cor:direct}
Let $\mu$ be a positive locally finite Radon measure on $\R^4$. In $L^2(\mu;L^2(Z))$, the closure of finite sums of compact smooth product tests in the integrated common graph norm is the measurable maximal graph. This holds for the three pair channels, and also after adjoining the three multiplication coordinates $\rho_1^2,\rho_2^2,\rho_3^2$ (with the corresponding additional integrability conditions).
\end{corollary}
\begin{proof}
Write $J_\rho u=(u,D_{12}u,D_{13}u,D_{23}u)$, with the multiplication outputs appended in the second case. The measurable maximal graph is closed, by passing to a fiberwise convergent subsequence of graph components and using distributional closedness in each fiber. The two cases have possibly different domains, but each fixed-fiber graph is unchanged as a set by adjoining scalars. Choose a countable set $\phi_n$ of compact smooth shape tests dense in $H^2$ on each support exhaustion of the test space. The polynomial dependence on $\rho$ of the coefficients implies $J_\rho\phi_n$ is continuous and locally bounded in $\rho$. It follows from Theorem~\ref{thm:core} that the chosen tests are dense in each fiber graph. If $F$ in the global closed graph is orthogonal to all $\alpha(\rho)J_\rho\phi_n$ for $\alpha\in C_c^\infty(\R^4)$, then the locally integrable functions $\ip{F(\rho)}{J_\rho\phi_n}$ vanish $\mu$-almost everywhere by uniqueness of distributions of locally finite measures. Intersect the full-measure sets for the countably many tests. Fiber graph density gives $F=0$ there. This proves the global density. In particular this argument needs no parameter-uniform constants in the local estimates.
\end{proof}

\begin{corollary}[Independence of simultaneous domains from scalar extensions]\label{cor:extensions}
For fixed $\rho$, let $D_{j,\min}$ denote the closure of the individual expression on compact tests and $D_{j,\max}$ its distributional maximal realization. For any family of closed realizations $E_j$ satisfying $D_{j,\min}\subset E_j\subset D_{j,\max}$, the intersection of the domains of any two distinct channels equals $\Dmax$ of the triple, and the restrictions to this common domain are independent of the choices. Compact tests are dense in that joint graph. The closure of each individual restriction to the joint domain is $D_{j,\min}$, not necessarily $E_j$. In particular these conclusions hold for any self-adjoint realizations extending the compact-test operators, when such realizations exist.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:core} gives compact-test approximants converging simultaneously in the three outputs. Thus $\Dmax\subset\operatorname{Dom}D_{j,\min}$ for every $j$. Conversely a vector in the domains of two such realizations has the two distributional outputs in $L^2$, and the third is in $L^2$ by the fixed-parameter Casimir identity \eqref{eq:cas}. This proves the equality and identifies the actions. For each $j$, its restriction to the joint domain extends the compact-test operator and is contained in $D_{j,\min}$; taking closures proves equality. Self-adjoint extensions lie between the minimal operator and its adjoint, which is the distributional maximal realization by formal symmetry. This is an elementary functional-analytic consequence of the simultaneous core theorem.
\end{proof}
The same sandwich argument applies to the intersection of all three integrated channels in Corollary~\ref{cor:direct}, or to all six when the three multiplication channels are included. For only two integrated pair channels one must additionally require $c_\rho u\in L^2$: the fixed-fiber Casimir scalar need not be bounded on the parameter measure. The fixed-fiber result alone does not justify dropping that integrability condition. For example, take counting measure on $\rho^{(n)}=(0,0,0,n)$, $n\ge2$, and a fixed nonzero $\phi\in C_c^\infty(Z)$. Put $u(\rho^{(n)})=n^{-2}\phi$. Equations \eqref{eq:L}--\eqref{eq:M} show that $D_{12}u$ and $D_{13}u$ have summable squared norms (their coefficients grow at most linearly in $n$ on this support). But $c_{\rho^{(n)}}=(n^2-2)/2$, so $D_{23}u(\rho^{(n)})\to\phi/2$ in $L^2(Z)$ and is not square integrable over the counting measure. The extra integrability condition is therefore genuinely needed in general. In particular the existence of an invariant common dense domain for particular spectral extensions in \cite{RouteB} is logically different from compact-test density for their whole intersection. Transporting this observation to a source representation requires the exact gauge and domain identifications; it does not establish individual essential self-adjointness.

\paragraph{Conditional spectral interpretation.}
Fix $\rho$ and suppose that, with matching source labels, kernel orientation and normalization, the two Racah-channel transforms of Ismagilov~\cite{Ismagilov} are unitary maps $\mathcal U_{12},\mathcal U_{23}$ from the present flat space onto a spectral space $L^2(M,\dd\mu)$ and satisfy, for $f\in C_c^\infty(Z)$,
\[
 \mathcal U_{ij}D_{ij}f=E_{ij}\mathcal U_{ij}f,\qquad
 E_{ij}(m,\sigma)=\tfrac12(\sigma^2-m^2-\rho_i^2-\rho_j^2-1),\quad ij=12,23.
\]
Here $m$ and $\sigma$ are the matched discrete and real spectral coordinates. The precise source identification, including at exceptional labels, is a hypothesis of this paragraph. Define
\begin{equation}\label{eq:spectralgraph08}
 X_{\rm spec}=\{u\in L^2(Z):E_{ij}\mathcal U_{ij}u\in L^2(M,\dd\mu),\ ij=12,23\}.
\end{equation}
Closedness of multiplication by each real measurable $E_{ij}$, applied to compact-test graph approximants, gives $\Dmin\subseteq X_{\rm spec}$. Conversely, for $u\in X_{\rm spec}$, unitarity and the test identity give (with inner product linear in the first variable)
\[
 \ip{u}{D_{ij}f}=\ip{E_{ij}\mathcal U_{ij}u}{\mathcal U_{ij}f}
 =\ip{\mathcal U_{ij}^*(E_{ij}\mathcal U_{ij}u)}{f}.
\]
Formal symmetry identifies these as the two distributional outputs, and \eqref{eq:cas} supplies the third. Hence $X_{\rm spec}\subseteq\Dmax$, and Theorem~\ref{thm:core} yields equality throughout. This conditional interpretation is not a deduction of the common-core theorem from separate spectral decompositions. The proofs of Theorems~\ref{thm:core}--\ref{thm:cut} and the preceding graph-domain results do not require these spectral hypotheses. In particular, no independent verification of source unitarity for all labels, scalar essential self-adjointness, or identification with a group-averaging quotient is asserted here.

The closed common graph defines a positive self-adjoint form operator $I+T^*T$ where $Tu=(D_{12}u,D_{13}u,D_{23}u)$. This standard construction does not imply that each scalar channel is essentially self-adjoint on compact tests. Nor does common graph equality give an ordinary joint projection-valued measure for the noncommuting pair; the nonzero commutator on invariant compact tests would obstruct such a realization agreeing there. We make no assertion about deficiency indices, products or higher-word common domains, or spectral type of individual extensions. Likewise, identifying this flat Hilbert space with a group-averaged physical space is a separate representation and source-domain problem, not part of the theorem.

\section{Scalar hypergeometric comparison}\label{sec:comparison}
The connection with the scalar hypergeometric expression in \cite[Eq. (1.1)--(1.3), Thms. 1.1--1.2]{MN} can be made explicit. Write $\alpha=1+\ii A_0$, $b=2+\ii B_0$, with $A_0=(-\rho_1+\rho_2+\rho_3-\rho_4)/2$ and $B_0=-\rho_1+\rho_2$. Define a smooth single-valued unitary multiplier on $L^2(Z)$ by
\[
 U_\rho(z)=|z|^{-\ii A_0}|1-z|^{\ii(A_0-B_0)}.
\]
Writing $H=z(1-z)\partial_z^2+(1-2z)\partial_z$, direct differentiation gives
\begin{equation}\label{eq:wardgauge}
 U_\rho^{-1}LU_\rho=H+\frac{A_0^2}{4z}+\frac{(A_0-B_0)^2}{4(1-z)}-\frac12-\frac{\rho_1^2+\rho_2^2}{4}.
\end{equation}
The same formula holds with barred coordinates and derivatives, keeping the real coefficients unchanged. In fact for a multiplier with logarithmic derivative $f$ the transformed coefficients are $d$, $b(z)+2df$, and $c+b(z)f+d(f'+f^2)$. Here $f=-\ii A_0/(2z)-\ii(A_0-B_0)/(2(1-z))$, which removes the imaginary first-order coefficient; the scalar term gives \eqref{eq:wardgauge}.

For comparison restrict the hypergeometric problem to real parameters $a_h,b_h$, so its density is positive. A formal complex-parameter continuation is not used as a unitary weighted-space identification. The holomorphic branch is
\[
 \mathfrak D=d\partial_z^2+[a_h+b_h-(2a_h+1)z]\partial_z-a_h^2.
\]
Its density relative to area is $\mu_h=|z|^{2(a_h+b_h-1)}|1-z|^{2(a_h-b_h)}$. The map $J_h v=\mu_h^{1/2}v$ is a unitary map from the weighted space to the flat one. The identical coefficient calculation gives
\begin{equation}\label{eq:mngauge}
 J_h\mathfrak D J_h^{-1}=H-\frac{(a_h+b_h-1)^2}{4z}-\frac{(a_h-b_h)^2}{4(1-z)}-\frac14.
\end{equation}
Thus the pole coefficients have opposite weak signs for real parameters. If two such flattened scalar branch expressions in the same coordinate are related by a smooth nowhere-zero scalar multiplier, their already equal first-order terms force its logarithmic $z$ derivative to vanish. It then leaves the holomorphic expression unchanged. Equating the two pole coefficients, even allowing a constant scalar shift, requires $A_0=B_0=0$ and $a_h=b_h=1/2$. In particular, on $\rho_1=\rho_2$, $\rho_3=\rho_4$, $D_{12}$ is the sum of the two hypergeometric branches at $(1/2,1/2)$ minus the scalar $1/2+\rho_1^2$. This is an identity on compact tests (and of the associated distributional expressions), not a comparison of selected self-adjoint extensions. It does not exclude more general coordinate changes, nonlocal unitary equivalences or complex-parameter generalizations. The commuting pair in \cite{MN} differs from the noncommuting distinct-pair system here even on this parameter slice. We therefore do not infer the common-core theorem from that scalar spectral result, or claim exhaustive priority.

\clearpage
\section*{AI assistance and verification status}
OpenAI ChatGPT was used extensively in preparing and reviewing this manuscript and its supporting materials. Its recorded use includes analytic reconstruction of arguments, targeted literature comparison, English and \LaTeX\ drafting and editing, and symbolic and computational diagnostics. The human contributor specified the review scope and authorized preparation of this editorial candidate. The contributor's technical understanding and personal verification of every proof are not certified by the AI review.

An adversarial AI review of the preceding v0.9-review used separate manuscript-first assignments within the same model system, without relying on earlier internal verdicts. It reconstructed the stated arguments under their hypotheses and reported no substantive mathematical correction. This nonformal review does not constitute external human peer review, proof-assistant verification, or statistical independence between different models. Exact finite calculations and replay support the particular algebraic and reproducibility checks recorded; they do not formally verify the infinite-dimensional theorems.

The spectral interpretation in Section~\ref{sec:integral} remains conditional and is not used in the common-core proof. Source-specific unitarity at all labels, individual essential self-adjointness and identification with a physical group-averaging space are not established here. The literature comparison is limited to the sources and statements identified in the text; comprehensive historical priority clearance has not been completed. No priority is claimed for general analytic tools.

The contributor has studied the main ideas and selected arguments. Complete personal understanding and independent verification of all proofs are not claimed. This preprint invites independent scrutiny.

\end{document}